\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amssymb,booktabs,microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One Transverse Integral Reflection and the Small Salem Spectrum},
 pdfauthor={Shiwei Chen},pdfsubject={Salem numbers and integral Lorentzian lattices},
 pdfkeywords={Mahler measure, reflection, interlacing, integral moments, Pisot number}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\LL}{\lambda_L}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\hatp}[1]{\widehat{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ze}[1]{\href{https://doi.org/10.5281/zenodo.#1}{Zenodo #1}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Spec}{Spec}

\title[One reflection and the small Salem spectrum]{One Transverse Integral Reflection\\and the Small Salem Spectrum}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}.
Released under the MIT License.}
\date{December 19, 2026}
\subjclass[2020]{Primary 11R06, Secondary 11E12, 20F55, 51F15}
\keywords{Salem number, Lehmer's problem, Lorentzian lattice, reflection, interlacing, integral moments}
\begin{document}
\begin{abstract}
Suppose the axis of a hyperbolic isometry of an integral Lorentzian
lattice crosses an integral reflecting mirror transversely. We prove
that the only spectral radius in $(1,20/17]$ is Lehmer's number. Neither the rank nor the
reflecting norm is prescribed. At this radius the normalized cyclic
lattice generated by the marked normal has exactly 22 possibilities
and maximum rank 34. The same list classifies probability measures with integral moments
supported on $[-2,2]$ and a single additional atom of positive mass
in $(2,689/340]$. We deduce a gap for strict integral trace interlacing with
arbitrary finite cyclotomic supplements and for both signs of Salem's
construction in every exponent at least two. The proof uses exact
finite computations. Its rank bound comes from testing two moving
blocks of orbit pairings and excluding interactions between orbits.
\end{abstract}
\maketitle

\section{Introduction}

A geodesic on the hyperboloid can pass through many chambers during
one translation. We ask what a single crossing tells us about the
translation length. Consider Lehmer's polynomial \cite{Lehmer} and
its trace polynomial
\begin{align*}
 L(z)&=z^{10}+z^9-z^7-z^6-z^5-z^4-z^3+z+1=z^5 R(z+z^{-1}),\\
 R(X)&=X^5+X^4-5X^3-5X^2+4X+3 .
\end{align*}
Let $\LL=1.176280818259\ldots$ be the real zero of $L$ above one.
We use the constants
\[
 s=17/20,\qquad B=s+s^{-1}=689/340 .
\]
The signs of $R$ at $-2,-3/2,-1,0,2,B$ alternate, starting negative.
Modulo two it has no linear factor and has remainder $X$ modulo
$X^2+X+1$. Thus it is irreducible. At an interior root the discriminant
$X^2-4$ is negative, so it cannot be a square in the trace field.
The quadratic lift $L$ is therefore irreducible. Direct substitution
brackets $10^{12}\LL$ between $1176280818259$ and $1176280818260$.

An integral lattice is a finite free abelian group $\Lambda$ with an
integer-valued symmetric bilinear form. We assume its real form is
nondegenerate of negative index one. A mirror $a^\perp$, with $a^2>0$,
is integral if
\[
 s_a x=x-2(x,a)a/a^2
\]
preserves $\Lambda$. We call a meeting with a geodesic transverse if
the geodesic is not contained in the mirror. Let $\Spec$ be the set of
spectral radii of hyperbolic lattice isometries having such a crossing
on their projective axis, in all ranks.

\begin{mainthm}[Single mirror]\label{thm:A}
Every such isometry $T$ satisfies $\rho(T)\ge\LL$, and
\[
                 (1,20/17]\cap\Spec=\{\LL\}.
\]
The reflecting norm is arbitrary. Sheet reversal is allowed. There is
no restriction on the chamber stabilizer left after folding the axis.
\end{mainthm}

For a given crossing choose a primitive lattice normal $a$, rescale the
form by $2/a^2$, and use the sign of $T$ preserving a sheet. The
\emph{marked cyclic lattice} carries the rescaled form, the action,
and the distinguished vector $a$ on
$\Gamma_a=\sum_{j\in\Z}\Z T^j a$. An isometry of these data intertwines
the actions and carries one marked vector to the other.

\begin{mainthm}[Marked classification]\label{thm:B}
At $\rho(T)=\LL$, each transverse integral mirror has even primitive
square in the original lattice. There are exactly 22 normalized marked
cyclic types, listed in Table~\ref{tab:all}. Their maximum rank is 34.
All ambient realizations are obtained by integral scaling, adding an
orthogonal positive definite finite-order summand, and taking invariant
integral overlattices preserving the reflection and primitivity, with
optional negation of the action.
\end{mainthm}

A Salem number $\lambda$ here has irreducible monic polynomial
$P_\lambda(z)=z^gR_\lambda(z+z^{-1})$ of degree $2g\ge4$ with roots
$\lambda,\lambda^{-1}$ and conjugates on the unit circle.
Write $\Phi_j$ for the cyclotomic polynomial, and $\Psi_j$ for the
minimal polynomial of $\zeta+\zeta^{-1}$ for primitive $\zeta$ of
order $j$. In particular $\Psi_1=X-2$ and $\Psi_2=X+2$. For a finite
set $I$ of positive integers put
\[
 Q=R_\lambda\prod_{j\in I}\Psi_j,\qquad c(I)=\sum_{j\in I}\ph(j).
\]
A strict integral interlacer is a monic $h\in\Z[X]$ of degree
$\deg Q-1$ with one zero in every open gap between successive zeros
of $Q$.

\begin{mainthm}[Interlacing and measures]\label{thm:C}
For every integer $b\ge0$ the following conditions are equivalent.
\begin{enumerate}
\item A sheet-preserving integral Lorentzian realization of
$P_\lambda$ with positive definite finite-order complement of rank
at most $b$ admits a transverse integral mirror. The splitting is
required only over $\Q$.
\item Such a realization exists on an even lattice with a transverse
vector of square two and a cyclic saturated Salem sublattice.
\item There is a strict integral interlacer for some $Q$ with $c(I)\le b$.
\end{enumerate}
Consequently any such $\lambda$, at any finite cost, is $\LL$ or
exceeds $20/17$. At $\LL$ there are exactly 22 pairs $(I,h)$, ten
with $I$ empty and maximum cost 24.

More generally let $\nu$ be a positive Borel probability measure on
$[-2,2]\cup\{u+u^{-1}\}$ with a positive exterior atom and integral
power moments of all orders. If $1<u\le20/17$, then $u=\LL$ and
$\nu$ is one of the 22 finite measures with Cauchy transform $h/Q$
in Table~\ref{tab:all}.
\end{mainthm}

\begin{mainthm}[Both signs]\label{thm:D}
Let $P$ be the monic minimal polynomial of a Pisot number, put
$\eps=\sgn P(0)$ and $P^*(z)=z^{\deg P}P(1/z)$. Every real zero
$u>1$ of either polynomial $z^mP\pm\eps P^*$, $m\ge2$, is $\LL$ or
exceeds $20/17$. Equality $u=\LL$ occurs only for the plus sign with
$\eps=-1$. The 22 inputs $(m,P)$ are given by Table~\ref{tab:all}
and formula~\eqref{eq:inverse}. Nineteen have $m=2$, and one each has
$m=3,4,8$.
\end{mainthm}

\subsection{Relation to earlier work}
McMullen proved the optimal lower bound for Coxeter groups in their
geometric representations \cite[Theorem 1.1]{McCox}. Hironaka
\cite{Hir} related particular Coxeter actions to link monodromy.
For the chamber geometry see Vinberg \cite{Vin1,Vin2}. In our setting
a word of reflections is followed by a chamber symmetry. Passing to
a power even for a finite symmetry would lose an exponent in the bound.
An expanding symmetry must also be considered.

The immediate precedents are the papers of Timothy Alec Salem.
We use his folding principle \cite[Theorem 1]{Twist} and word determinant
\cite[Theorem 1]{Words}. The folded inventory of 239 diagrams and
272 patterns, the examples of twists 8, 10 and 12, and the large-twist
two-orbit problem are already in \cite{Words}. Its Theorem 3 treats
one orbit for a nonhyperbolic residual symmetry. Theorem 6 and its
corollary concern the exponent-two problem under further conditions.
The root-lattice construction and circulant reduction appear in
\cite[Theorems 7 and 13]{Roots}. The unsigned finite one-orbit theorem
and the cubic trace test are from \cite{Unsigned}. The bounded-level
theory \cite{Level} gives qualitative gaps. The two-exponent reduction
\cite[Theorem 4 and Proposition 16]{TwoExp} includes the $203/200$
bound and concrete transverse crossings in that construction.

The equality inputs in Theorem~\ref{thm:D} are prior data. Timothy Alec
Salem \cite[Theorems 1--3]{Exp} proved the result for $m\ge3$ and
treated a range starting at $203/200$ for $m=2$. His accompanying
computation contains the same nineteen exponent-two polynomials.
Here we recover them from the marked classification and exclude the
remaining interval down to one. Boyd's work \cite{Boyd77,Boyd78}
provides background on Salem's construction and the exponent distinction.

Zichen Huang developed the integral moment formulation, support
arithmetic and prefix tests in
\cite[Theorems 1 and 2, Proposition 11]{Huang} and \cite{HuangSupp}. Our application fixes the mass at one
and allows unlimited supplement degree. The interlacing construction of
McKee and Smyth \cite[Theorem 7.3]{MSInter} uses auxiliary rational
equations. Here the prescribed trace factor must occur in the denominator
of a positive proper fraction of mass one. Their integer symmetric
matrix theorem \cite{MSMat} concerns a different realization condition.

Arithmetic realization and surface dynamics provide related spectra.
See Gross and McMullen \cite{GM} for unimodular lattices, McMullen
\cite{McK3,McSurf,McGlue,McPos} for surface entropy and lattice glue,
and Blanc and Cantat \cite{BC} for birational dynamics. A realization
alone need not supply a crossing. Conversely our hypotheses require
no surface. For comparison with small-measure computations, general
background and bounds in terms of sparsity see
\cite{MRW,Smyth,Chen}. We use no database of small Salem numbers.

\subsection{Proof strategy}
The key intermediate statement is a rank bound for the original
marked vector throughout the proposed interval. For one orbit we place
two blocks at a variable distance, then use a moment calculation to
recover eight possible rational functions. A recurrence bounds the gap
between two successive nonzero cross pairings. This rules out a second
interacting orbit. For individually semidefinite orbits we bound the
common periods and the cost of attaching an extra orbit. A fresh
moment calculation on the original marked lattice then proves isolation.
This last step is needed because deleting letters can decrease the radius.
Section~\ref{sec:borel} removes the finite-support assumption.
Section~\ref{sec:pisot} treats the Pisot application and
Section~\ref{sec:limits} examines the boundary cases. The proof is
computer-assisted. Appendix~\ref{app:check} specifies the exact tests
and their implementation.

\section{From a crossing to a word}\label{sec:word}

\subsection{The plane and the chamber}
Use the sheet $(x,x)=-1$ on which $\cosh d(x,y)=-(x,y)$.
Changing $T$ to $-T$ if necessary preserves both the projective action
and the spectral radius. For any sheet-preserving isometry $g$, the
real expanding generalized space is totally isotropic, since inverse
iterates on it tend to zero. It has dimension at most one. Preservation
of the form gives reciprocal spectrum. If $\mu=\rho(g)>1$, the two
future null rays with eigenvalues $\mu,\mu^{-1}$ span a split plane
$P$ with Euclidean orthogonal complement $E$. In particular $g$ is
semisimple. On the geodesic in $P$ it translates by $\log\mu$, and
\[
 -(x,gx)=(1+\norm{x_E}^2)\cosh(\log\mu)-(x_E,gx_E)
 \ \ge\ \cosh(\log\mu).
\]
Thus $\log\rho(g)\le d(x,gx)$, also at radius one. At radius one there
is a fixed nonzero causal vector. Indeed the projective action on a
compact affine ball section of the closed future cone has a fixed
point by Brouwer, and the multiplier must be one. The orthogonal of
this vector is positive semidefinite. An integral isometry fixing a
timelike vector has finite order by compactness and discreteness.

Transversality to the axis of $g$ is equivalent to the projection of
the normal to $P$ being spacelike. For such a projection its orthogonal
in $P$ is a timelike line. A zero projection instead gives a containing
mirror.

Denote the prescribed normal by $a_*$ and its original primitive
square by $k$. A primitive choice exists since the image of $1-s_{a_*}$
is a rational line. Use the rescaled form $(\, ,\, )$ obtained by
multiplying by $2/k$. Take the arrangement of all integral mirrors of
the same primitive square $k$. For each corresponding primitive normal
$a$, $(x,a)\in\Z$ for $x\in\Lambda$ since $x-s_ax=(x,a)a$. We use
only this integrality in the rescaled space.

The arrangement is invariant under lattice isometries and locally
finite. Over a compact ball the norm-two spheres in the positive
definite point orthogonals are uniformly bounded in any fixed Euclidean
coordinates, hence meet the lattice in only finitely many vectors.
Orient facet normals of a chamber $C$ to pair negatively with its
interior and call them simple. Two different simple normals satisfy
$(a,b)\le0$. Otherwise $s_ab=b-(a,b)a$ has opposite signs at relative
interior points of the two facets and its mirror cuts $C$.
A facet reflection sends $C$ to the adjacent chamber by invariance
and local finiteness.

\begin{lemma}[Folding, cf.\ {\cite[Theorem 1]{Twist}}]\label{lem:fold}
There are simple normals $a_1,\ldots,a_l$ of one chamber and
$\sigma C=C$ with $T=w_l\sigma$, where $w_i=s_{a_1}\cdots s_{a_i}$.
For some $i$, $a_*=\pm w_{i-1}a_i$. Every subword in its original
order, including the empty word, satisfies
\begin{equation}\label{eq:fold}
                    \rho(w'_l\sigma)\le \rho(T).
\end{equation}
\end{lemma}
\begin{proof}
Slide a translation segment $[y,Ty]$ on the axis until it has the
specified crossing in its interior and no transverse crossings at
the ends. Local finiteness permits this choice and allows mirrors
containing the axis. Choose a chamber $C$ incident to $y$. Approximate
the ends independently from the interiors of $C$ and $TC$ by generic
points so the joining segment crosses one wall at a time through
facet interiors. Only finitely many mirrors meet a compact neighborhood
of the segment. Each occurs at most once. Pass to a subsequence
with fixed ordered crossings and convergent crossing points. The
specified mirror separates the approximating ends and must occur.

Pull each wall back by the previous prefix. Induction gives chambers
$w_iC$ and actual normals $\pm w_{i-1}a_i$, whence the factorization.
On the original segment apply $w'_iw_i^{-1}$ to the piece after the
$i$th crossing, starting with the identity. At a retained letter the two
maps agree, and at an omitted one the corresponding reflection fixes
the joint. This works also for limiting joints on containing walls and
pieces of zero length. The resulting path joins $y$ to $w'_l\sigma y$
and has length $\log\rho(T)$. Apply the displacement inequality.
\end{proof}

\subsection{The determinant}
For any selected letters $b_1,\ldots,b_t$ in order, let $P$ have
these columns and $P^\dagger$ their pairing rows. Let $J$ be upper
unitriangular with $J_{ij}=(b_i,b_j)$ for $i<j$. Applying the
reflections from right to left subtracts $Pc$ from $x$, with
$Jc=P^\dagger x$. The determinant lemma gives the word equation
of Timothy Alec Salem \cite[Theorem 1]{Words},
\begin{equation}\label{eq:word}
 \frac{\det(1-zs_{b_1}\cdots s_{b_t}\sigma)}{\det(1-z\sigma)}
 =\det\left(J+\sum_{n\ge1}z^n P^\dagger\sigma^n P\right).
\end{equation}
Indeed the update to $1-z\sigma$ is $zPJ^{-1}P^\dagger\sigma$.
The identity holds formally and in the disk of convergence of the
resolvent. No independence of the columns is needed.

In Sections~\ref{sec:word}--\ref{sec:family} assume $1<\rho(T)\le1/s$. Equality with $1/s$ is impossible as a rational
noninteger cannot be an algebraic integer. Thus every ratio in
\eqref{eq:word} is positive at $s$, by \eqref{eq:fold} and continuity
from zero.

\subsection{The alternatives}
The distinct $\sigma$-orbits met by the letters will be called active.
They consist of simple normals, as $\sigma$ preserves outward
orientation. We first treat an infinite orbit or one with indefinite
span. Otherwise the active orbits are finite and individually positive
semidefinite. If $\sigma$ were hyperbolic in this latter case, all
their normals would be perpendicular to its split plane, by pairing
with the eigenrays of a fixing power. All prefixes would fix that
plane pointwise. It would also be the plane of $T$ and every crossed
mirror would contain its axis.

Consequently in this latter case $\rho(\sigma)=1$, and the whole
active span must be indefinite. Indeed if it were positive semidefinite,
the reflections would fix its radical, act orthogonally on the quotient
by the radical and trivially on the ambient quotient by the span.
On the radical and the ambient quotient $T$ would induce the action
of $\sigma$, excluding expansion on every part of the flag.
We may then select an inclusion-minimal indefinite union and one
letter from each of its orbits in word order. Throughout, the formal
Gram matrix of any family has at most one negative direction, since
it is a pullback of the ambient form. An actual span containing a
timelike vector is nondegenerate.

\section{Two moving blocks}\label{sec:lag}

Fix a simple normal $a$ of an infinite or individually indefinite
orbit. In this section write $a_i=\sigma^ia$ and
\[
 g_j=(a_0,a_j)=g_{-j},\qquad g_0=2,\qquad w_j=-g_j\quad(j>0).
\]
The $w_j$ are nonnegative integers up to but excluding the first
return. At a finite period $q$ we have $w_q=-2$ and
$w_j=w_{q-j}$ for $0<j<q$. The circulant adjacency matrix with zero
diagonal and off-diagonal weights $w_j$ has largest eigenvalue its
row sum $S$. Hence finite indefiniteness means $S\ge3$. The orbit
sum has square $q(2-S)$, so it is timelike and $\rho(\sigma)=1$.
In an infinite orbit the weights are unbounded. Otherwise the integral
pairings form finitely many consecutive states for the invertible
characteristic recurrence of $\sigma$. A repeated state forces
periodicity in both directions, repeating the positive diagonal at
a distinct simple normal. A weight greater than two gives an
indefinite pair. In either case let $d,e$ be the positions of the
first two units of weight, with multiplicity.

\begin{prop}[Lag bounds]\label{prop:lag}
For the finite indefinite case, and for the infinite case with
$\rho(\sigma)\le20/17$, one has $d\le29$ and $e\le60$.
\end{prop}

\subsection{Two necessary tests}
Put $\mu=\rho(\sigma)$, $Y=\mu+\mu^{-1}$, so $2\le Y\le B$. Define
\begin{equation}\label{eq:kernel}
 h_j=Yg_j-g_{j-1}-g_{j+1},\qquad |h_j|\le h_0=2Y+2w_1 .
\end{equation}
The inequality follows from positive semidefiniteness of the two-sided
kernel $(h_{i-j})$. For $\mu>1$ the self-adjoint operator
$Y-\sigma-\sigma^{-1}$ vanishes on the split plane and is positive on
its Euclidean complement. Pair it against the orbit. At $\mu=1$ use
the Gram matrix of $(1-\sigma)a_i$ in the orthogonal of a fixed
causal vector.

For any nonempty finite sum $v$ of orbit vectors with $v^2\le0$,
\begin{equation}\label{eq:causal}
                          (v,\sigma v)\ne0.
\end{equation}
Indeed $v$ pairs strictly negatively with an interior chamber point.
Two orthogonal nonzero causal vectors would be proportional and null,
so that $\sigma v=cv$ with $c>0$. Then
$(v,a_i)=c^{-i}(v,a_0)$ all have one weak sign. Vanishing of $v^2$
forces them all to vanish, putting an indefinite span in $v^\perp$.

Suppose $d\le29$ and $e\ge61$. In the finite case $e\le q/2$ since
$w_d=1$, there is a reflected copy at $q-d$ and at least one further
unit, and the list is symmetric. If also $d\ge2$, take
$v=a_0+a_d+a_e+a_{e+d}$. The four edges of the cycle with successive
steps $d,e,-d,-e$ have weights at least one, giving $v^2\le0$.
In $(v,\sigma v)$ the lags $1,d\pm1,e-1,e-d\pm1$ contribute zero,
since below $e$ only $d$ is occupied and $e-d-1>d$. No return is
reached. Thus \eqref{eq:causal} requires
\begin{equation}\label{eq:guard}
              w_{e+1}+w_{e+d-1}+w_{e+d+1}>0\qquad(d\ge2).
\end{equation}
Repeated lags at $d=2$ do not affect this test.

At a variable center $x$ take the two lists of indices $k-1-i,x+j$,
$0\le i,j<k$. Equal and opposite vectors on the two lists give
\begin{equation}\label{eq:blocks}
 A+H\succeq0,\quad A-H\succeq0,\qquad
 A_{ij}=h_{|i-j|},\quad H_{ij}=h_{x-k+1+i+j}.
\end{equation}
The initial weights through $k$ specify $A$, and the word of weights
from $x-k$ to $x+k$ specifies $H$. On extending the radius, the two
new weights enter just the extreme diagonal corners of $H$. This
makes the test independent of the distance to the center.

\subsection{Finding the first center}
Suppose $d\ge30$. We claim some ten consecutive weights before return
have sum at least three. Unboundedness suffices for an infinite orbit.
In a finite one suppose no such window exists. A weight two would
have zero neighbors. Since $w_1=0$, the sum $a_0+a_j$ at this lag
would be null and orthogonal to its translate, violating
\eqref{eq:causal}. Larger weights are excluded by assumption. Order
the $S$ occupied positions in $[d,q-d]$. Every third position is at
least ten beyond the first of its triple. Thus
\begin{equation}\label{eq:qbound}
 q\ge2d+10\fl{(S-1)/2}\ge5S+50 .
\end{equation}

All nonprincipal eigenvalues of the adjacency $W$ are at most two
by index one. For $S=3,4$ there are at most two steps up to sign,
including a possible antipode. Record the phases of each character
at these steps in eight equal half-open arcs per circle. Since $q>64$,
two characters share a box. Their quotient has eigenvalue at least
$S/\sqrt{2}>2$. For $S\ge5$ use the cubic test of \cite{Unsigned}.
We have $\tr W=0$, $\tr W^2=qS$ and $\tr W^3\ge0$. Apply
$(t-2)(t+c)^2$ with $c=(S+2)/3$, whose nonprincipal contributions
are nonpositive. It follows that
\[
 q(2cS-2S-2c^2)\le(S-2)(S+c)^2,\qquad
 q\le 4S+10+36/(S-4).
\]
The coefficient on the left is $2(2S+1)(S-4)/9$. The upper bound
contradicts \eqref{eq:qbound}, already at $S=5$.

Let $x$ end the first such ten-window. Then $w_x>0$, so all lags
$x-29,\ldots,x+29$ are positive and before return, by symmetry
in the finite case. Every segment of at most ten preceding positions
has weight at most two, by extension to a ten-window before $x$.
From \eqref{eq:kernel} at $x-1$,
$w_x\le h_0+Yw_{x-1}\le4B<9$.

\subsection{Exhaustion at the two centers}
Start with center values $1,\ldots,8$ and empty initial weights
through 29. Prepend a nonnegative integer whose sum with up to nine
already known left neighbors on its right, strictly before $x$, is
at most two. Append any nonnegative integer passing the necessary
tests from \eqref{eq:blocks}. From radius nine require the window
ending at $x$ to have weight at least three. Appendix~\ref{app:check}
proves that the exact enclosures used for these extensions contain
every feasible real $Y$. The calculation visits 153534 nodes, with
nine at radius 28 and zero at 29. Thus $d\le29$.

If $e\ge61$, center instead at $x=e$. Through lag 31 the initial
weights consist of one unit at $d$. Since $e-31\ge30>d$ and $e+31<q$
in the finite case, all left extensions through radius 31 are zero.
At $x-1$, \eqref{eq:kernel} gives
$1\le w_x\le4+2\one_{d=1}$ by integrality. Use these starts for all
$1\le d\le29$ and impose \eqref{eq:guard} as soon as radius $d+1$
is reached for $d\ge2$. The total is 168211 nodes and every layer at
radius 31 is empty. This proves Proposition~\ref{prop:lag}. Neither
search assumes an upper bound on $x$.

\section{One letter, integral moments and interactions}\label{sec:one}

\subsection{An inverse determinant}
For an orbit as in Section~\ref{sec:lag} take the single letter $a$
in the gallery, and put $U=s_a\sigma$. Applying \eqref{eq:word}
twice, using $\sigma=s_aU$, gives
\begin{equation}\label{eq:one}
 F_a(z)=\frac{\det(1-zU)}{\det(1-z\sigma)}
       =1+\sum_{j\ge1}g_jz^j,\qquad
 H(z)=\frac1{F_a(z)}=1+\sum_{j\ge1}(a,U^ja)z^j .
\end{equation}

\begin{lemma}\label{lem:inverse}
We have $\tau=\rho(U)>\mu=\rho(\sigma)$, and $a^\perp$ is transverse
to the axis of $U$.
\end{lemma}
\begin{proof}
For an infinite orbit $F_a=1-\sum_{j\ge1}w_jz^j$. At $\mu>1$ the
plane splitting gives $g_j=b(\mu^j+\mu^{-j})+O(1)$, where $2b$ is
the square of the plane projection of $a$. Unboundedness and the
sign imply $b<0$. Thus the weight series diverges at $1/\mu$.
At $\mu=1$ infinitely many positive integers suffice. There is a zero
$r\in(0,1/\mu)$ with negative derivative. In the finite case $\mu=1$
and
\begin{equation}\label{eq:finite}
 F_a(z)=\frac{1+z^q-\sum_{j=1}^{q-1} w_jz^j}{1-z^q}.
\end{equation}
The numerator takes the values $1$ at zero and $2-S<0$ at one.
Its first zero $r$ in this interval must be simple as it corresponds
to an expanding eigenvalue, hence $F_a'(r)<0$.

In both cases $r=1/\tau$ by index one. The coefficient of
$(1-\tau z)^{-1}$ in $H$ is $-1/(rF_a'(r))>0$. By the split plane
formula applied to $U$, it is half the square of the new plane
projection of $a$. This proves transversality.
\end{proof}

\subsection{The moment representation}\label{sec:mom}
Let $D_n(z+z^{-1})=z^n+z^{-n}$, so $D_0=2$, $D_1=X$ and
$D_{n+1}=XD_n-D_{n-1}$. For any sheet-preserving hyperbolic action
$U$ with a transverse normalized normal $a$, put $C_n=(a,U^na)$.
Then
\begin{equation}\label{eq:measure}
 C_n=\int D_n(X)\dd\nu(X),\qquad
 \supp\nu\subset[-2,2]\cup\{\xi\},\qquad \xi=\tau+\tau^{-1}.
\end{equation}
Use half the square of the split projection at $\xi$ and half the
squared Euclidean projections at the traces $2\cos\theta$ of the
rotations, grouping equal traces and including the eigenspaces at
$\pm1$. The mass at $\xi$ is positive and the total mass is one.
For a lattice action the nodes are algebraic integers, being
eigenvalues of $U+U^{-1}$. With an integral reflection, $C_n\in\Z$.
The power moments $M_n=\int X^n\dd\nu$ are integral as well, since
$M_0=1$ and, for $n>0$,
\begin{equation}\label{eq:binom}
 M_n=C_n+\sum_{1\le j<n/2}\binom nj C_{n-2j}
              +\one_{2\mid n}\binom n{n/2}.
\end{equation}
The last term is included only for even $n$. Conversely integral
power moments give integral $C_n$ by the recurrence. For $N$ nodes
the real cyclic dimension is
\begin{equation}\label{eq:freq}
             2N-\#\bigl(\supp\nu\cap\{-2,2\}\bigr).
\end{equation}
Indeed each distinct eigenvalue with nonzero projection contributes
one complex dimension by Vandermonde inversion. A rotation trace
gives two frequencies except at the endpoints. The split projection
has both components nonzero.

\subsection{Local tests for the next integer}
In the small interval we have $2<\xi<B$ by \eqref{eq:fold}.
Consider the four weights in the indicated order, numbered from zero,
\[
 f_0=1,\quad f_1=2+X,\quad f_2=689-340X,\quad
 f_3=(2+X)(689-340X).
\]
All are nonnegative on the support and strictly positive at $\xi$.
The matrices
\[
 G_k(f)=\left(\int X^{i+j} f(X)\dd\nu\right)_{0\le i,j<k}
\]
must be positive semidefinite. At step $n\ge1$ test $G_{k+1}(f)$
whenever $2k+\deg f=n$. Thus the weights are $f_1,f_2$ at odd steps
and $f_0,f_3$ at even steps. The previous blocks are positive definite
until a zero determinant stops the branch. Only the last diagonal
uses $M_n$. The two determinants are affine in $M_n$ with slopes
of opposite sign, since each slope is the leading coefficient of
$f$ multiplied by the positive determinant $\det G_k(f)$. They give a finite integer interval.

At a zero determinant take the primitive integral polynomial $p$ with
positive leading coefficient furnished by the kernel, of degree $k$
by the preceding block. Then $\int p^2 f\dd\nu=0$, so $p$ vanishes at
every node of $f\nu$, including $\xi$. The previous positive definite block
requires at least $k$ such nodes by the rank of its evaluation matrix. Thus for $k>0$ the roots are exactly
those nodes. Their elementary symmetric functions are rational
algebraic integers, hence integers. Primitivity forces $p$ to be monic.
At $k=0$ a zero is impossible. A monic $p$ with $p(2+y)$ coefficientwise
nonnegative has no exterior root. At the other monic stops the program
checks exact division by $R$ and coefficientwise nonnegativity of
$(p/R)(2+y)$. This leaves just $\LL+\LL^{-1}$ above two.

\subsection{The return is a separate child}
Return to $U=s_a\sigma$. The inequalities $F_a(s)>0$ and
\eqref{eq:finite} bound the weighted sum before return by $1+s^q$,
strictly, or by one for an infinite orbit. At step $n$ with prefix
$w_1,\ldots,w_{n-1}$ write $\beta=1-\sum_{i<n}w_i s^i$. We have
$\beta+s^n>0$. If the next step is not the return, the new integer
$j=w_n\ge0$ satisfies
\begin{equation}\label{eq:budget}
                    j s^n<\beta+s^{n+1}
\end{equation}
because any future return has $q\ge n+1$. Separately, if the prefix
is palindromic with sum at least three, test $q=n$ with $j=-2$
using only the entry budget. In both cases inversion of
\eqref{eq:one} gives
\begin{equation}\label{eq:return}
                 C_n=j+\sum_{i=1}^{n-1}w_i C_{n-i}.
\end{equation}
In particular $H(0)=1$ whereas $C_0=2$. The coefficient at the
return comes from $g_q=2$, even though the numerator in
\eqref{eq:finite} ends in $+z^q$.

Equations \eqref{eq:binom} and \eqref{eq:return} give $M_n$ as a
known integer plus $j$. Intersect the nonnegative choices in
\eqref{eq:budget} with the determinant interval and test $-2$
independently. Discard a prefix with no unit when $n>29$ or fewer
than two when $n>60$, by Proposition~\ref{prop:lag}. The search
enters 47066 steps after this test. Its greatest depth is 89.
There are 49 nonmonic stops, 513 monic stops with no exterior root
by translation, and seven retaining $R$. The latter have $(n,i)$
for weight $f_i$ given by
\[
 (10,0),\ (16,0),\ (18,0),\ (22,0),\ (26,0),\ (27,1),\ (34,0).
\]
The only return reaching both determinant inequalities occurs at 29.
Its numerator in \eqref{eq:finite} is divisible by $L$. Some finite
orbits have already stopped at a singular block before their return.

\subsection{Recovering the full series}
For a nonzero polynomial $p$ put $\hatp p(z)=z^{\deg p}p(z+z^{-1})$.
At a retained singular block take $Q=p$ for $i=0$ and
$Q=(X+2)p$ for $i=1$. This includes the only possible missing atom
at $-2$. The measure must have
\begin{equation}\label{eq:cauchy}
 \int\frac{\dd\nu(x)}{X-x}=\frac{h(X)}{Q(X)},\qquad
 H(z)=\int\frac{1-z^2}{1-xz+z^2}\dd\nu(x)
     =(1-z^2)\frac{\hatp h(z)}{\hatp Q(z)} .
\end{equation}
The kernel identity follows by summing $D_n$ for $n\ge1$ with
constant term one. For $N=\deg Q$, $h$ is the polynomial part of
$Q(X)\sum_{j=0}^{N-1}M_jX^{-j-1}$. It is determined at the stopping
step even if there is cancellation. Thus the finite prefix suffices
to recover the whole rational function.

\begin{table}[ht]
\centering\small
\caption{Single-letter possibilities. The third column lists the
multiset $J$ of interior offsets. The interval $[15,27]$ includes
both ends and the extra 21 is a second copy.}\label{tab:orbits}
\begin{tabular}{rrlr}
\toprule
Step & Period & $J$ or formula & $\lfloor10^6 F_a(s)\rfloor$\\
\midrule
10&12&$5,6,7$&944\\
16&18&$5,7,11,13$&1178\\
18&24&$7,8,11,13,16,17$&1583\\
22&28&$5,11,13,14,15,17,23$&1583\\
26&42&$11,12,13,[15,27],21,29,30,31$&2607\\
27&36&$5,12,13,14,16,20,22,23,24,31$&1724\\
29&29&$6,11,13,14,15,16,18,23$&1770\\
34&$\infty$&\eqref{eq:inf}&3459\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:orbits} gives the exact results. For each finite
singular stop the check is
\[
 \hatp Q(z)(1-z^q)=(1-z^2)\hatp h(z)
                       \left(1+z^q-\sum_{j\in J}z^j\right).
\]
Together with the direct return this gives \eqref{eq:finite} in seven
cases. The first positive $g_j$ equals two at $q$, forcing the oriented
simple normal to return. For the last stop the identity is
\begin{equation}\label{eq:inf}
         F_a(z)=\frac{L(z)\Phi_{35}(z)}
                {(1-z^2)(1-z^3)(1-z^{29})}.
\end{equation}
There is a cubic pole at one. After subtraction of a constant polynomial
the denominator shows that $g_j$ for $j\ge1$ is quadratic or lower
on each residue class modulo 174. Indeed all poles have multiplicity
at most three and are 174th roots of unity. For $1\le j\le174$ the
checks give $g_j\le0$, $g_{j+174}\le g_j$ and
$g_{j+348}-2g_{j+174}+g_j<0$. This proves all the signs. The growth
argument in Lemma~\ref{lem:inverse} would give a pole strictly inside
the unit circle for a hyperbolic residual. Thus none survives.

The space $S_a=\operatorname{span}_{\R}\sigma^{\Z}a$ is also the
$U$-cyclic space of $a$, as either cyclic space is stable under $s_a$.
For the seven singular stops $2\deg Q\le34$. For the direct return
there are only 29 vectors. From \eqref{eq:freq} and the last column,
\begin{equation}\label{eq:small}
       r_a=\dim S_a\le34,\qquad 0<F_a(s)<3460/10^6 .
\end{equation}
The rank estimate uses the trace support even if the period is 42.

\begin{prop}\label{prop:alone}
Every other active orbit is orthogonal to $S_a$.
\end{prop}
\begin{proof}
Otherwise choose one occurrence from each of the two orbits in
their actual order $a_1,a_2$, writing $b$ for the other letter.
The sequence $c_j=-(a_1,\sigma^j a_2)$ is nonzero and consists of
nonnegative integers for all $j\in\Z$. It satisfies an invertible
characteristic recurrence of order $r_a$ on $S_a$, moving $\sigma$
to the other argument as $\sigma^{-1}$ if necessary. No $r_a$
consecutive terms vanish. Let $p\ge0$ and $q\ge1$ be least with
$c_p,c_{-q}>0$. The $p+q-1$ intervening zeros give
\[
                        m=p+q\le r_a\le34 .
\]
If the orbit of $b$ has period $t$, we also have $m\le t$.
The determinant \eqref{eq:word} for these two letters gives
\[
 F_a(s)F_b(s)>
 \left(\sum_{j\ge0}c_js^j\right)
 \left(\sum_{j\ge1}c_{-j}s^j\right)\ge s^m .
\]
Lag zero occurs in precisely one factor because of $J$.
For an infinite orbit $F_b(s)\le1$, and in the finite case
$F_b(s)\le(1+s^t)/(1-s^t)\le(1+s^m)/(1-s^m)$.
Thus $F_a(s)>s^m(1-s^m)/(1+s^m)>3460/10^6$ by 34 rational
comparisons, contradicting \eqref{eq:small}.
\end{proof}

\subsection{A direct realization of the minimum}\label{sec:twelve}
On twelve generators indexed modulo twelve put diagonal two and
pairing $-1$ at differences $5,6,7$, zero elsewhere. The constant
row sum is $-1$. On nonconstant characters the adjacency eigenvalues
are $2\cos(5\pi j/6)+(-1)^j\le2$ for $1\le j\le11$.
Equivalently the Gram matrix on successive differences is positive
semidefinite. Quotient the free lattice by its integral Gram kernel.
The kernel is saturated and spans the real radical by rational
elimination. We obtain a Lorentzian lattice with shift $\sigma$
and integral norm-two reflections. Distinct generators stay distinct
since their differences have square at least four. The shift fixes
the timelike sum. For the first generator $a$,
\[
        1-z^5-z^6-z^7+z^{12}=(1-z+z^2)L(z).
\]
Equation~\eqref{eq:one} and the positive pole coefficient in
Lemma~\ref{lem:inverse} give a transverse crossing for $s_a\sigma$
of radius $\LL$. The sign argument for this coefficient uses only
the finite row sum and the plane splitting here.

\section{Finite families and the marked rank bound}\label{sec:family}

Suppose now that each active orbit is finite and individually positive
semidefinite. Choose a minimal indefinite union as in
Section~\ref{sec:word}. The two-orbit case in Section~\ref{sec:pair}
requires a period bound for arbitrary orbit sizes. For larger families
we reproduce the folded inventory of \cite{Words}. We then exclude
attachments to all surviving diagrams. Write $d_i$ for the orbit sizes and $a_i$ for the
chosen representatives in gallery order.

\subsection{The folded form}
For each orbit let $U_i(z)$ be the polynomial listing the internal
offsets with multiplicities $-(a_i,\sigma^h a_i)$ at $1\le h<d_i$.
Put $b_i=U_i(1)$ and $\alpha_i=2-b_i$. By the row sum $b_i\le2$,
so the list is empty, a single antipode, or $h,d_i-h$ with repetition
allowed. For $i<j$ let $e=e_{ij}=\gcd(d_i,d_j)$ and set
\[
 V_{ij}(z)=\sum_{h=0}^{e-1}-(a_i,\sigma^h a_j)z^h,\qquad
 S_{ij}=S_{ji}=V_{ij}(1).
\]
Both sizes are periods of the cross sequence, hence so is $e$.
For ordered $i\ne j$ set $B_{ij}=d_j S_{ij}/e_{ij}$. Put $R_0$
equal to the matrix with diagonal $\alpha_i$ and off-diagonal
$-B_{ij}$. The orbit sums have Gram matrix $E=\diag(d_i)R_0$.
In the full form $2I-A$ the adjacency $A$ is symmetric nonnegative.
Averaging a nonnegative Perron vector over the shift gives a nonzero
vector on orbit sums with the same eigenvalue. Thus indefiniteness
is detected by $E$, and the orthogonal character spaces off the
constants must be positive semidefinite by index one.

On the free formal family the reciprocal characteristic determinant of
the selected product followed by the shift is, by \eqref{eq:word},
\begin{equation}\label{eq:folded}
\begin{aligned}
 \mathcal F(z)&=\prod_i(1-z^{d_i})\det K(z),\qquad K=D-W,\\
 D_i(z)&=\frac{1+z^{d_i}-U_i(z)}{1-z^{d_i}},\qquad W_{ii}=0,\\
 W_{ij}(z)&=\frac{V_{ij}(z)}{1-z^e},\qquad
 W_{ji}(z)=\frac{z^e V_{ij}(z^{-1})}{1-z^e}\quad(i<j).
\end{aligned}
\end{equation}
Here $D$ is diagonal. The shift determinant supplies the prefactor.
Every actual relation is in the formal radical, fixed pointwise by
reflections and acted on with finite order by the shift. A zero in
$(0,1)$ therefore persists on the actual invariant span.

For $0<z<1$ all $D_i>0$. For two internal steps the numerator is
$(1-z^h)(1-z^{d_i-h})$. The nonnegative matrix $D^{-1}W$ starts
at a strictly upper triangular matrix at zero. If its Perron root
reaches one or more at $z_0\le s$, continuity gives a determinant
zero at or before $z_0$, contrary to \eqref{eq:fold}. In particular
a nonpositive determinant at $s$ excludes a case.

We use the symmetric comparison
\begin{equation}\label{eq:geometric}
 W^0_{ij}=\frac{S_{ij}z^{e/2}}{1-z^e}\le\sqrt{W_{ij}W_{ji}},\qquad
 W^0_{ii}=0 .
\end{equation}
The inequality is Cauchy--Schwarz. For an irreducible nonnegative
matrix $M$ with right and left Perron vectors $u,v>0$, the matrix
with entries $\sqrt{M_{ij}M_{ji}}$ sends $(\sqrt{u_i v_i})_i$ to
at most $\rho(M)(\sqrt{u_i v_i})_i$, again by Cauchy--Schwarz.
Minimality ensures connectivity. Applying this to $D^{-1}W$ bounds
the largest eigenvalue of $D^{-1/2}W^0D^{-1/2}$ by $\rho(D^{-1}W)$.
Failure of positive semidefiniteness of $D-W^0$ suffices to exclude.

For an underlying tree, the determinant and all principal minors
depend on each edge only through $W_{ij}W_{ji}$, since nontrivial
permutation cycles must be transpositions. This product equals
$z^e/(1-z^e)^2$ for one unit link, and for two unit links it equals
\[
            \frac{z^e(2+z^\Delta+z^{-\Delta})}{(1-z^e)^2},
\]
where $\Delta$ is the ordinary absolute difference of offsets in
$[0,e-1]$. In particular it need not be the shorter cyclic distance.

\subsection{Two orbits of arbitrary period}\label{sec:pair}
Write $d_1=ep,d_2=eq$, $\gcd(p,q)=1$, $r=pq$,
$D_*=er=\lcm(d_1,d_2)$, $V=\sum v_j z^j=V_{12}$, $S=V(1)$,
$c=\alpha_1\alpha_2$ and $A_i=2-U_i$. We have
\begin{equation}\label{eq:chars}
 rS^2>c,\qquad r|V(\zeta)|^2\le A_1(\zeta)A_2(\zeta)
                  \quad(\zeta^e=1,\ \zeta\ne1).
\end{equation}
The first inequality is the negative determinant on orbit sums
after normalization. For the second, pair the character sums with
coefficients $\zeta^j$ divided by the square roots of the sizes.
The $p$ and $q$ copies of each residue yield cross modulus
$\sqrt r\,|V(\zeta)|$. The two diagonal entries are $A_i(\zeta)$.

Write $[\,\cdot\,]_0$ for the constant coefficient modulo $z^e-1$.
Set $g_0=[A_1A_2]_0\le4+b_1b_2$. Summing \eqref{eq:chars} away from
one and using Parseval yields
\begin{equation}\label{eq:var}
 r\sum_j(v_j-S/e)^2\le g_0-c/e,\qquad
 rS(e-S)\le eg_0-c .
\end{equation}
The second inequality uses $\sum v_j^2\ge S$. For any integer vector
of length $e$ and sum $N$, the sum of squared deviations from its mean
is at least $a(e-a)/e$ for $a=N\bmod e$. Moving a unit from a largest
to a smallest entry decreases the sum until the entries differ by
at most one.

\begin{lemma}\label{lem:missing}
If $D_*\ge33$, the number $M$ of zero positions in $v$ satisfies
$rM\le8$.
\end{lemma}
\begin{proof}
First suppose orbit one has two internal offsets $h,d_1-h$.
Multiply the character inequality by
$|1+\zeta^h+\cdots+\zeta^{(m-1)h}|^2$. The first $A_i$ telescopes
to $|1-\zeta^{mh}|^2$ after multiplication. The convolution of
$V$ with the geometric sum has total $mS$. Writing $u_2(t)$ for the
second internal counts folded modulo $e$, the variance bound and
Parseval give, for $a=mS\bmod e$ and $t=mh\bmod e$,
\begin{equation}\label{eq:tel}
 r a(e-a)/e\le [(2-z^{mh}-z^{-mh})A_2]_0
        =4\one_{t\ne0}-2u_2(0)+2u_2(t).
\end{equation}
The principal term on the right vanishes before summation. Average
over $1\le m\le e$. If $o$ is the order of $h$ modulo $e$, the right
side averages at most $4(1-1/o)+2b_2/o\le4$. For
$k=e/\gcd(e,S)$ the left side averages $D_*(1-k^{-2})/6$, by summing
over $a=je/k$, $0\le j<k$. At $D_*\ge33$ this forces $k=1$.
Then $S/e\ge1$, so \eqref{eq:var} gives $rM\le8$. Interchanging
the orbits gives the same conclusion.

Now $b_1,b_2\le1$. Fold $v$ modulo $h=e$ if all internal offsets
vanish modulo $e$, and modulo $h=e/2$ otherwise. Only an antipode
can occur and a nonzero residue is $e/2$. On the $h$th roots the
right side in \eqref{eq:chars} equals $c$. For the folded vector
$y$ write $Q_0=\sum y_i^2\ge S$ and $R_j=\sum_i y_i y_{i+j}$
cyclically. Summing the character inequality first directly and
then multiplied by $|\sum y_i\zeta^i|^2$ gives
\[
 r S(h-S)\le c(h-1),\qquad
 rh\sum_j R_j^2\le rS^4+c(hQ_0-S^2).
\]
Here $\sum R_j=S^2$ and $R_0=Q_0$, whence
$\sum R_j^2\ge Q_0^2+S^2-Q_0$ by integrality. We have
$r(2S-1)>c$ from $rS^2>c$ for $c=1,2,4$ by checking $S=1,2$
and using $2S-1\ge5$ thereafter. Thus $r(Q_0^2-Q_0)-cQ_0$ is
increasing for $Q_0\ge S$. Substitution and division by $S$ give
\begin{equation}\label{eq:fourth}
             h\{r(2S-1)-c\}\le S(rS^2-c).
\end{equation}

Suppose $S<e/2$. Then \eqref{eq:var} implies
$rS(1-rS/D_*)\le5$. Since $7(1-7/33)>5$ and the expression
increases up to $D_*/2$, we have $rS\le6$. For $c\le2$ this gives
$S/h\le12/33$, and $rS(1-S/h)\le c$ sharpens the bound to $rS\le3$.
For $c=1,2,4$ respectively there are $4,3,9$ positive integer pairs
$(r,S)$ under these caps with $rS^2>c$. Taking the maximum of
\[
 (e/h)\,rS(rS^2-c)/(r(2S-1)-c)
\]
with $e/h$ bounded by $2,2,1$ respectively gives $12,14,192/7$.
By \eqref{eq:fourth} each is an upper bound for $D_*$ in its case,
a contradiction.

Thus $S\ge e/2$. If $M>e/2$, the variance sum is at least
$S^2M/(e(e-M))\ge e/4$ by Cauchy--Schwarz, contradicting
\eqref{eq:var}. Otherwise counting mixed pairs in
$e^{-1}\sum_{i<j}(v_i-v_j)^2$ bounds it below by $M(e-M)/e$.
The same comparison at seven gives $rM\le6$.
\end{proof}

At $s$ the determinant test excludes the pair whenever
\begin{equation}\label{eq:threshold}
 V(s)V(s^{-1})\ge\mathcal T,\qquad
 \mathcal T=s^{-e}(1-s^e)^2D_1(s)D_2(s)\le s^{-e}(1+s^e)^2 .
\end{equation}
The last bound uses $d_i\ge e$ and discards internal steps.
Suppose $D_*\ge33$ and use Lemma~\ref{lem:missing}.
Both $V(s)$ and $s^{e-1}V(s^{-1})$ are at least
$\sum_{j=M}^{e-1}s^j$. For $e\ge16$ use $M\le8$. For $5\le e\le15$
use $M\le2$ as $r\ge3$. At $(M,e)=(8,16),(2,5)$ direct substitution
gives $s(\sum_{j=M}^{e-1}s^j)^2>(1+s^e)^2$, which improves with
$e$ increasing or $M$ decreasing. If $e\le4$, then $r\ge9$ so $M=0$
and $\max d_i\ge6$ since $d_1d_2=eD_*\ge33$. The cross product
$W_{12}W_{21}$ is then at least
\[
 \frac{s}{(1-s)^2}>
 \frac{(1+s)(1+s^6)}{(1-s)(1-s^6)}\ge D_1(s)D_2(s).
\]
This proves the exclusion for every $D_*\ge33$.

For $D_*\le32$, by \eqref{eq:threshold} we need only test
$S^2\le V(s)V(s^{-1})<\mathcal T\le s^{-32}(1+s^{32})^2<14^2$.
Enumerate $d_1\le d_2$, sorting internal lists on a tie. This symmetry
preserves the diagonal product and permits every ordered cross list.
Use \eqref{eq:var}, \eqref{eq:tel} in both orientations when applicable
for $1\le m\le e$, and the folded second and fourth moment inequalities
when applicable. Of 5686 shape pairs, 8997 choices with $S$ pass
$rS^2>c$ and $S^2<\mathcal T$. The filters leave $69,12,4,2$ choices
of totals $1,2,3,5$ respectively.

Enumerate sorted offset lists with minimum zero. Subtracting the
minimum without wrap preserves the product and all character moduli.
Of 20128 lists, 869 have positive determinant at $s$. Test the
actual Gram form on successive differences in each orbit, spanning
the complement of the orbit constants. Exactly three pairs pass,
each with a single unit link. They are the first three rows of
Table~\ref{tab:families}.

\subsection{Three or more orbits}
Let $m\ge3$ be the number of orbits in the minimal family.
Every proper principal submatrix of $E$ is positive semidefinite.
By connectivity this forces $\alpha_i\in\{1,2\}$. On each edge
$u=B_{ij},v=B_{ji}$ satisfy
\begin{equation}\label{eq:edge}
 uv\le\alpha_i\alpha_j,\qquad d_i u=d_j v,\qquad S_{ij}=\gcd(u,v).
\end{equation}
The last equality uses coprimality after dividing the sizes by their
gcd. Each edge therefore has one unit link, except possibly
$u=v=2$ with $\alpha_i=\alpha_j=2$. There we may have a doubled
offset or two distinct unit links. Rescale $E$ by diagonal congruence
to $2I-\mathcal A$. The symmetric adjacency has squared edge weights
$4uv/(\alpha_i\alpha_j)\in\{1,2,3,4\}$. Any connected subgraph on
at most $m-2$ vertices has radius strictly less than two. Otherwise
adding a neighboring vertex strictly increases the radius, violating
the proper principal condition.

\begin{lemma}[Folded size bound, cf.\ {\cite[Proposition 2]{Words}}]
We have $m\le10$.
\end{lemma}
\begin{proof}
Suppose $m\ge11$. No connected subgraph on at most nine vertices
has radius at least two. A unit tree with three arms of lengths
$a,b,c$ has radius two if
$1/(a+1)+1/(b+1)+1/(c+1)=1$, by the positive eigenvector linear
on each arm down to zero one step past the leaf.

A shortest cycle must have length at least ten. A neighbor off it
would give arms $(1,3,3)$. A spanning shortest cycle is chordless.
A heavier edge would contain, by comparison, a path of weights
$1,\sqrt2,1,1$ of radius two (successive leading determinants of
$2I-\mathcal A$ are $2,3,2,1,0$). A unit cycle has radius two,
also impossible for the whole indefinite diagram.

In a tree a star has radius the square root of the sum of its squared
edge weights. This excludes degree four, squares three and four next
to another edge, and square two at degree three. An internal edge
of square two would give the forbidden five-vertex path, since one
of its sides must extend further. Replace each remaining doubled
weight $\sqrt2$ at a leaf by two unit leaves. On normalized symmetric
leaf coordinates this recovers the original adjacency, and each
antisymmetric coordinate contributes zero. Any forbidden small
subgraph after replacement would give one on at most as many original
vertices, by including missing twins and then collapsing pairs.

In this simple tree two branching vertices at distance $h\le4$
would give a path with four extra leaves on $h+5\le9$ vertices,
of radius two by assigning two to the path and one to the leaves.
For diameter at most six all branch vertices would be this close,
and with at most one branch the tree has at most ten vertices
(the longest two arms sum to at most six). For diameter at least
seven, a branch on a longest path at least two steps from both ends
gives $(1,3,3)$ or $(1,2,5)$. Branches can thus occur only one step
from an end, and any off-path arm there is a single leaf by maximality.
Even with both extra leaves the radius is two by the same path
eigenvector. This contradicts indefiniteness.
\end{proof}

\subsection{Enumeration and the common period}
Start with the two possible single diagonals. Any connected positive
semidefinite or minimal indefinite diagram is obtained by extending a
connected positive semidefinite diagram, since a leaf of a spanning
tree can be removed. Use primitive sizes $d_i^0$ of gcd one.
Connectivity and \eqref{eq:edge} determine all size ratios.
Try both new diagonals. Each first attachment $(u,v)$ at vertex $i$
specifies the new size $d_i^0u/v$. At each other vertex try no link
or every compatible pair in \eqref{eq:edge}, then clear denominators
and normalize. A partial star of squared weight sum greater than four
omitting some old vertex is impossible. Test $E$ for positive
semidefiniteness and retain an indefinite matrix only if all single
deletions pass. Identify matrices by simultaneous permutations of
rows and columns. The positive semidefinite counts in sizes one
through nine are
\[
                 2,\ 9,\ 14,\ 16,\ 18,\ 17,\ 18,\ 18,\ 17 .
\]
There are 239 minimal diagrams for $3\le m\le10$. Distinguishing a
doubled offset from a split pair produces 272 patterns, as in
\cite{Words}. These counts precede any bounds on actual sizes.

Put $g=\gcd_i(d_i/(3-\alpha_i))$. An orbit with $\alpha_i=1$ is
antipodal and has even size. For $\zeta^g=1$ all orbits carry the
character and every antipodal phase is one. On the unnormalized
character sums the Gram matrix is $\diag(d_i)$ times $R_0$ with
opposite phases on the two directions of each link. Indeed the
pairing sums a whole row with factors $\zeta^h$ and then repeats
it $d_i$ times. For $\zeta\ne1$ its determinant is nonnegative.

Remove phases on a spanning tree by diagonal conjugation. If
$b=\#\{\text{links}\}-m+1$, counting a doubled offset once, the
remaining chord phases give a determinant $f$ of the phased $R_0$
in $b$ Laurent variables. Each variable has exponents between $-1$
and $1$ by the permutation formula. Interpolation at $1,-1,2$
in each variable verifies for all patterns that
\begin{equation}\label{eq:phase}
 f(Z)=C-\sum_{\nu\ne0}h_\nu Z^\nu,\qquad
 h_\nu=h_{-\nu}>0\text{ on the support},\qquad f(1)=-A<0.
\end{equation}
When $b>0$ and $C>0$ it also verifies $b=1$ and $C\le h_1$.

For some tuple $t\bmod g$ we need
$f_t(z)=f((z^{t_j})_j)\ge0$ on every nonprincipal $g$th root.
The same tuple works for all these roots because the gauge uses
sums and differences of fixed offsets. This bounds $g$ as follows.
\begin{enumerate}
\item For $b=0$ the constant is negative, so $g=1$.
\item For $C<0$ the average over the roots is at least $-A/g$ and
at most $C$, giving $g\le A/(-C)$.
\item For $C=0$ choose a largest $h_\nu$ and set $l=\nu\cdot t$.
Average after multiplication by $1+(z^l+z^{-l})/2$. The average
is at least $-2A/g$ and at most $-h_\nu$ from the two opposite
terms. Hence $g\le2A/h_\nu$.
\item For $b>0,C>0$ the single phase must be primitive, or a
nonprincipal character would give $-A$. For $g\ge7$ some character
gives $C-2h_1\cos(2\pi/g)<0$. Thus $g\le6$.
\end{enumerate}
The largest cap is nine. For each $g$ within its cap try all $g^b$
tuples until one works, allowing coincidences. Reduce $f_t$ modulo
$z^g-1$ and test the circulant with those coefficients on successive
differences. Its Fourier eigenvalues off the constants are exactly
the required values. If some antipodal primitive size is odd the
actual sizes are $2g d_i^0$, and otherwise they are $g d_i^0$.
Indeed in the first case the common multiplier must be even and
the list of antipodal primitive sizes together with twice the other
primitive sizes has gcd one. In the second, dividing the even
antipodal sizes by two leaves gcd one.

\subsection{Survivors and attachment costs}
The 272 patterns have counts $180,68,18,5,1$ at $b=0,\ldots,4$.
The counts by number of orbits are
\[
\begin{array}{c|rrrrrrrr}
 m&3&4&5&6&7&8&9&10\\ \hline
 \text{Minimal diagrams}&92&68&30&27&5&6&6&5\\
 \text{Patterns with sizes after the phase test}&228&94&41&30&7&7&7&5 .
\end{array}
\]
Of these 419 choices, 415 fail the symmetric test
\eqref{eq:geometric} at $z=(59/64)^2<s$, where all entries are
rational. All four remaining graphs are trees after merging parallel
edges. For the Gram test we may shift origins along the tree to set
one offset per edge to zero, choosing the smaller of two offsets
before shifting. Reversing an edge replaces a cyclic difference by
its negative and gives the conjugate test. For the word determinant
we keep the original ordinary difference.
\begin{itemize}
\item A path of three size-eight vertices has an antipode at the
first vertex, no other internal steps, one unit link on the first
edge and two distinct unit links on the second. Every difference
$1,\ldots,7$ fails the Gram test on orbit differences.
\item A path of sizes $6,6,6,2$ with the first antipodal, the others
empty and links single also fails. At $-1$ the normalized leading
determinants are $3,5,7,-1$.
\item On a path of three size-six vertices with no internal steps,
one unit link followed by a split pair, only differences $1,5$ pass
the Gram test. Here
\[
 \mathcal F(z)=(1+z^6)(1-z^{6-\Delta}-z^6-z^{6+\Delta}+z^{12}).
\]
For $\Delta=5$ it is negative at $s$. For $\Delta=1$ it contains $L$.
\item The remaining tree has ten singletons with unit links and arms
$1,2,6$. Its determinant is $L$.
\end{itemize}

\begin{table}[ht]
\centering\small
\caption{Minimal families below the cutoff. In the first three rows
the two internal lists are separated by a slash and the cross link
is single. The last column is defined in \eqref{eq:attach}.}
\label{tab:families}
\begin{tabular}{cllc}
\toprule
Sizes & Lists or structure & $\mathcal F/L$ & $A_H$\\
\midrule
$6,12$ & $\varnothing\,/\,(5,7)$ & $\Phi_4\Phi_6\Phi_{12}$ &16\\
$8,8$ & $\varnothing\,/\,(3,5)$ & $\Phi_{14}$ &9\\
$10,10$ & $(3,7)\,/\,(5)$ & $\Phi_{22}$ &8\\
$6,6,6$ & empty, path as above, $\Delta=1$ &
$\Phi_4\Phi_6\Phi_{12}$&16\\
$1$ ten times & tree with arms $1,2,6$ & $1$ &196\\
\bottomrule
\end{tabular}
\end{table}

For each surviving family $H$ of Table~\ref{tab:families},
$\det K_H(s)>0$. The program checks the polynomial identity in the
third column by interpolation of \eqref{eq:folded} and computes
\begin{equation}\label{eq:attach}
 A_H=\min_{i\in H}\fl{
 \frac{\det K_{H\setminus\{i\}}(s)}{\det K_H(s)}
 \frac{s^{d_i}}{(1-s^{d_i})^2}\frac{1-s}{1+s}} .
\end{equation}
The tree product rule makes these quantities independent of the
order and of all offsets except the specified difference.

If another active orbit $j$ meets $H$ nonorthogonally, select one
letter from it with the representatives of $H$ in their actual order.
Keep initially only its edge to some $i\in H$. The determinant at $s$
becomes
\[
 D_j\det K_H-W_{ij}W_{ji}\det K_{H\setminus\{i\}}.
\]
We have $D_j\le(1+s)/(1-s)$ and
$W_{ij}W_{ji}\ge s^{d_i}/(1-s^{d_i})^2$ by \eqref{eq:geometric}
and $e_{ij}\le d_i$. Since every $A_H>1$, the determinant is negative.
The Perron radius of $D^{-1}W$ exceeds one (otherwise the determinant
of $I-D^{-1}W$ is nonnegative). Restoring the other edges cannot
decrease it. This contradicts \eqref{eq:folded} and \eqref{eq:fold}.
Thus the whole interacting component is $H$ and spans at most
20 dimensions.

\begin{prop}[Return to the marked mirror]\label{prop:rank}
For every prescribed transverse integral mirror in the small interval,
\[
             \dim\operatorname{span}_{\R}T^\Z a_*\le34
             \qquad\text{and}\qquad k\in2\Z .
\]
\end{prop}
\begin{proof}
In the first alternative use $S_a$ from \eqref{eq:small} and
Proposition~\ref{prop:alone}. In the second use the span of $H$.
Either gives a $\sigma$-stable span $S$ containing a timelike vector,
of dimension at most 34, with every active normal in $S$ or $S^\perp$.
Every prefix preserves the splitting, hence so does $T$. Its split
plane lies in $S$ since $S^\perp$ is positive definite. By
Lemma~\ref{lem:fold}, $a_*$ is a prefix image up to sign. If it
came from $S^\perp$, its mirror would contain the whole axis. Thus
$a_*\in S$, regardless of repeated letters and of the radius of
the original word relative to its subwords.

If $k$ were odd, $k\mid2(x,a)_{\rm orig}$ would imply
$k\mid(x,a)_{\rm orig}$ for every arrangement normal and lattice
vector $x$. All rescaled pairings with these normals would be even.
Every finite row in Tables~\ref{tab:orbits} and \ref{tab:families}
has a unit pairing, and \eqref{eq:inf} has $g_{11}=-1$.
\end{proof}

\section{Interlacing and the complete list}\label{sec:class}

\subsection{The arithmetic of a finite measure}
We first give the passage between measures, cyclic lattices and
polynomials without an upper bound on the radius.

\begin{lemma}\label{lem:finite}
Let $\nu$ be a finitely supported probability as in
Theorem~\ref{thm:C}, with arbitrary $u>1$ and integral power moments.
The monic polynomial $Q$ of its distinct nodes belongs to $\Z[X]$.
Its Cauchy transform $h/Q$ has a strict integral interlacer $h$.
Conversely such an interlacer for a monic integral polynomial of
distinct real nodes gives a unique probability on those nodes with
integral power moments.
\end{lemma}
\begin{proof}
For nodes $x_i$ of masses $\nu_i>0$, $1\le i\le N$, the columns
$(M_j,\ldots,M_{j+N-1})^t$ are the Vandermonde matrix applied to
$(\nu_i x_i^j)_i$. The first $N$ columns form a basis over $\R$.
Their forward shift, conjugate to $\diag(x_i)$, preserves the
subgroup of $\Z^N$ generated by all columns. This is a full lattice,
even if a node is zero. The characteristic polynomial of the shift
is $Q$, hence integral. Expansion at infinity as in
\eqref{eq:cauchy} gives a monic integral numerator of degree $N-1$.
The residues $h(x_i)/Q'(x_i)$ are positive, equivalent by alternation
of signs to strict interlacing. Conversely these residues sum to
one from the leading coefficients. Division at infinity by a monic
integral denominator gives integral power moments.
\end{proof}

Write $F$ for the polynomial $\hatp Q$ with one copy of $z-1$
removed if $2$ is a node and one copy of $z+1$ removed if $-2$
is a node. This removes exactly the repeated frequencies, so $F$
is squarefree and monic integral with constant coefficient a unit.
Define
\begin{equation}\label{eq:model}
 \Gamma=\Z[z]/(F),\qquad T v=zv,\qquad a=1,\qquad
 (z^i,z^j)=\int D_{|i-j|}(x)\dd\nu(x).
\end{equation}
For each $x$ choose $z_x+z_x^{-1}=x$. The square of $v$ is
\[
                  \sum_x 2\nu_x v(z_x)v(z_x^{-1}).
\]
This evaluation formula proves descent to the quotient and invariance.
Evaluation at the distinct frequencies is invertible over $\C$.
Over $\R$ the exterior pair gives one split plane and every other
term is positive definite on its real coordinate or conjugate plane.
The form is even and integral by the moments and the diagonal two
on the powers basis. Multiplication by $z$ is an automorphism with
positive expanding eigenvalue $u$, hence preserves a sheet. The
primitive vector $1$ has square two and positive split projection
square, giving a transverse integral reflection. The rank is
\eqref{eq:freq}.

Conversely the cyclic data of Section~\ref{sec:mom} give this very
model. Indeed all represented frequencies occur in the vector,
so the annihilator of its orbit is generated by $F$ over $\C$ and
by monic division over $\Z$. Negative powers cause no change since
the constant term is a unit. Pairings agree by \eqref{eq:measure}.

For clarity, any integral sheet-preserving Lorentzian action of
radius $u>1$ has its reciprocal pair in one irreducible factor.
Every eigenvalue is a unit. The factor containing $u$ must contain
a conjugate of modulus less than one by its norm, and only $u^{-1}$
is available. Any other factors are cyclotomic. Indeed the powers
of an algebraic integer with all conjugates of modulus one have
monic polynomials of bounded degree and bounded coefficients, so two
powers agree. The same argument applies to $F$ above. The expanding
factor is Salem unless it is quadratic, in which case the integer
trace is at least three. The quadratic case cannot occur at $u\le1/s$.

\subsection{Every supplement budget}
For a Salem realization as in part (1) of Theorem~\ref{thm:C},
normalize the primitive normal and take its cyclic space. Its split
projection is nonzero, so it contains the entire rational irreducible
Salem factor. The positive definite rational complement has finite
action, also a consequence of compactness on its lattice intersection.
The action is semisimple. In a cyclic space each irreducible factor
occurs once, so the additional factors are $\prod_{j\in I}\Phi_j$
for a set $I$ and their total rank is $c(I)\le b$.
Taking traces pairs inverse frequencies, with one frequency at
each endpoint. This gives exactly $Q=R_\lambda\prod_{j\in I}\Psi_j$.
Section~\ref{sec:mom} and Lemma~\ref{lem:finite} give (3). No
integral orthogonal splitting was used.

Conversely (3) gives positive residues and model \eqref{eq:model}
with $F=P_\lambda\prod_{j\in I}\Phi_j$. The rational Salem and
cyclotomic spaces are orthogonal because eigenvectors can pair only
at inverse eigenvalues. The latter space is positive definite with
finite action and dimension $c(I)$. The saturated Salem intersection
is the ideal generated by $\prod_{j\in I}\Phi_j$ modulo $F$.
Indeed a representative must vanish at all compact supplemental
frequencies, and division by this monic product is integral. The
ideal is cyclic under $T$. This proves (2), which implies (1).

\subsection{A second moment enumeration}
We now apply \eqref{eq:measure} to the original $T,a_*$, with no
signs, returns or budget constraints on the coefficients of the
inverse series. Proposition~\ref{prop:rank} and \eqref{eq:freq} allow
at most 18 nodes, including both possible endpoints. The same bound
holds for every finite measure in the interval by \eqref{eq:model}.
Thus $G_{19}(1)$ must be singular at step 36.

Start anew with $M_0=1$. At each step enumerate every integer $M_n$
in the interval of the two determinant tests of
Section~\ref{sec:one}. Stop at the first zero determinant, or discard
a strictly positive branch at step 36. At a zero use the primitive
kernel test already proved. For weight $f_1$ or $f_3$ include $X+2$
in the candidate denominator in addition to $p$. Otherwise take $p$
alone, since $B$ cannot be a node. Recover $h$ by \eqref{eq:cauchy}
and cancel $X+2$ if it divides both polynomials. These operations
cannot lose a positive atom.

The search visits 47963 nodes. Every monic kernel polynomial not
excluded by translation is divisible by $R$ with quotient having
nonnegative coefficients after translation by two. There are 22
such terminal outputs and 22 distinct reduced fractions. In each,
division of $Q/R$ by distinct $\Psi_j$ for $1\le j\le35$ leaves one.
This last identity certifies exhaustion of the factors of each
output. No order bound was used to obtain the list.

\begin{table}[htbp]
\centering
\caption{All marked cyclic lattices, strict interlacers and measures
in the interval. Here $Q=R\prod_{j\in I}\Psi_j$. The coefficients
of $h$ run from the constant term through the leading one. The last
column gives the exponent in \eqref{eq:inverse}.}\label{tab:all}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rclc}
\toprule
Rank & $I$ & Coefficients of $h$ & $m$\\
\midrule
10 & $\varnothing$ & $-1,-4,-3,1,1$ & 2\\
10 & $\varnothing$ & $-1,-3,-1,2,1$ & 2\\
10 & $\varnothing$ & $0,-3,-3,1,1$ & 2\\
10 & $\varnothing$ & $1,-4,-4,1,1$ & 2\\
10 & $\varnothing$ & $1,-2,-3,1,1$ & 2\\
10 & $\varnothing$ & $1,-1,-2,1,1$ & 2\\
10 & $\varnothing$ & $1,0,-3,0,1$ & 3\\
10 & $\varnothing$ & $2,-2,-3,1,1$ & 2\\
10 & $\varnothing$ & $2,-1,-4,0,1$ & 8\\
10 & $\varnothing$ & $2,0,-4,0,1$ & 4\\
\addlinespace
16 & $4,12$ & $-2,-3,8,9,-6,-6,1,1$ & 2\\
16 & $4,12$ & $-1,-1,9,9,-6,-6,1,1$ & 2\\
16 & $14$ & $0,-4,0,10,0,-6,0,1$ & 2\\
16 & $14$ & $0,-4,2,10,-1,-6,0,1$ & 2\\
18 & $15$ & $3,0,-16,0,20,0,-8,0,1$ & 2\\
20 & $22$ & $-1,5,3,-20,-1,21,0,-8,0,1$ & 2\\
20 & $22$ & $2,5,-7,-20,5,21,-1,-8,0,1$ & 2\\
\addlinespace
22 & $5,15$ & $0,7,14,-21,-35,21,28,-8,-9,1,1$ & 2\\
26 & $3,4,12,15$ & $-1,-8,-2,54,49,-77,-76,44,44,-11,-11,1,1$ & 2\\
27 & $2,14,22$ & $3,3,-36,-36,105,105,-112,-112,54,54,-12,-12,1,1$ & 2\\
29 & $2,3,6,14,15$ & $-1,7,28,-56,-126,126,210,-120,-165,55,66,-12,-13,1,1$ & 2\\
34 & $35$ & $2,-13,-64,91,336,-182,-672,156,660,-65,-352,13,104,-1,-16,0,1$ & 2\\
\bottomrule
\end{tabular}
\end{table}

For every row of Table~\ref{tab:all} the factors give distinct real
nodes in the required set. Re-expand $h/Q$ to $M_{2N-2}$ and test
$G_N(1)$ for strict positive definiteness. By congruence with the
residue diagonal under the invertible real Vandermonde matrix,
this is equivalent to positivity of all residues. All 22 tests pass.
Thus every row is realized by \eqref{eq:model}. Distinct reduced
fractions have different moments, and hence different marked pairings
by \eqref{eq:binom}. The model also proves uniqueness for given
pairings. The row with $I=\{35\}$ attains rank 34 and cost 24.
The ten empty sets attain cost zero. We have proved
Theorem~\ref{thm:A}, the cyclic assertion of Theorem~\ref{thm:B}
and the finite assertions of Theorem~\ref{thm:C}. In particular
the isolation concerns the full word, without assuming its radius
equals that of a selected subword.

\subsection{All ambient enlargements}
Take a row of Table~\ref{tab:all}, multiply its form by an arbitrary
positive integer $t$, and form the orthogonal sum $M$ with any
positive definite integral lattice carrying a finite-order isometry
(the zero complement is allowed). Let $V$ be the direct-sum action.
On the discriminant group $M^\vee/M$ use the bilinear pairing modulo
$\Z$, where $M^\vee$ is the dual for the scaled sum. Choose any
subgroup on which this pairing vanishes identically, invariant under
$V$ and the marked reflection $s_a$, such that $a$ stays primitive in
the inverse image. Take that inverse image as the ambient lattice,
and use either $V$ or $-V$. Every choice works, as the real split
plane and transversality are unchanged. The bilinear condition is
exactly integrality, including for odd ambient lattices.

Conversely the given primitive square is $2t$ by
Proposition~\ref{prop:rank}. The original cyclic lattice is therefore
one of the scaled rows. Intersect its rational orthogonal complement
with the ambient lattice. This gives a positive definite full lattice
there with a finite-order action, and the sum of the two lattices
has finite index. Every integral enlargement lies in the dual and
gives exactly a subgroup as above. This proves Theorem~\ref{thm:B}.
The construction describes all possibilities and allows different
choices to give isometric ambient lattices. Scaling alone realizes
every positive even primitive square.

\section{Removing the finite-support assumption}\label{sec:borel}

We need a rationality argument at mass one. We give the details,
including the possibility that precisely half the trace measure
comes from uniform measure on the circle.

\begin{lemma}\label{lem:pisot}
Every Pisot number $\theta$ exceeds $20/17$.
\end{lemma}
\begin{proof}
Suppose otherwise. The product of conjugate moduli forces
$|P(0)|=1$ for its monic minimal polynomial $P$. If $P$ and $P^*$
have a common root they agree up to sign by irreducibility, with
positive sign since $P(1)\ne0$. The Pisot condition then forces a
quadratic with integral trace at least three. Otherwise consider
\[
 f(z)=\frac{1-\theta z}{\theta-z}\,
               \frac{P(z)}{P(0)P^*(z)} .
\]
The pole at $1/\theta$ cancels. This function is holomorphic on
the closed disk, of modulus one on its boundary, and $f(0)=1/\theta$.
The derivative of the second factor at zero is an integer $k$.
Schwarz--Pick gives
\[
 \left|k/\theta-(1-\theta^{-2})\right|\le1-\theta^{-2},
 \qquad 0\le k\le2(\theta-\theta^{-1})<1 .
\]
Thus $k=0$ and equality holds. The disk automorphism with this
value and derivative at zero is $(1-\theta z)/(\theta-z)$.
The second factor would be constant, a contradiction.
\end{proof}

\begin{lemma}\label{lem:rational}
Let an integer sequence $(c_n)_{n\ge0}$ be a finite sum of exponential
sequences plus $\int_{\T}z^n\dd\mu(z)$ for a finite complex Borel
measure $\mu$ on the unit circle. Its generating function is rational
over $\Q$, and the reciprocals of its poles are algebraic integers.
\end{lemma}
\begin{proof}
The leading $N$ by $N$ Hankel matrix $(c_{i+j})_{0\le i,j<N}$ is a
matrix of fixed bounded rank $k$ and norm $\exp(O(N))$ plus
\[
 B_N=\int_{\T}v(z)v(z)^t\dd\mu(z),\qquad
        v(z)=(1,z,\ldots,z^{N-1})^t.
\]
The trace norm (sum of singular values) of $B_N$ is at most
$N\norm{\mu}$, with total variation on the right. For each fixed
$\delta>0$ this matrix is a sum of a matrix of rank $r=o(N)$ and
a matrix of trace norm at most $\delta N$ for all sufficiently large
$N$. To see this, approximate the absolutely continuous density
in $L^1$ by a trigonometric polynomial. Its Hankel matrix has
bounded rank, since entries vanish for large $i+j$. Restrict the
singular part to a compact set of Haar measure zero, losing arbitrarily
little variation by regularity. For fixed $\eta>0$ partition the
circle into arcs of comparable lengths at most $\eta/N$. Only $o(N)$
arcs meet this compact set, since their union lies in a shrinking
neighborhood of it. Move the mass of each such piece to one point
of the arc. The trace norm cost per unit variation is at most
\[
  (\norm{v(z)}+\norm{v(w)})\norm{v(z)-v(w)}
                 \le 2N^2|z-w|,
\]
by splitting the difference of outer products. Taking $\eta$ and
the lost variations sufficiently small proves the assertion.

For decreasing singular values a perturbation of rank at most $k$
bounds the $(k+i)$th singular value of the sum by the $i$th of the
unperturbed matrix, by intersecting the test space in the min--max
principle with the kernel of the perturbation. Thus the first $k$
singular values of the full matrix have product at most $\exp(CN)$
with $C$ independent of $\delta$. The next $r$ have sum at most
$N\norm{\mu}$, and the last $l=N-k-r$ have sum at most $\delta N$.
The absolute determinant is bounded by
\[
                \exp(CN)(N\norm{\mu}/r)^r(\delta N/l)^l
\]
with empty groups omitted. Since $r/N\to0$, the upper limit of its
$N$th root is at most $e^C\delta$. Letting $\delta$ decrease to zero
and using integrality proves eventual vanishing of the leading
determinants.

Let $d$ be the last nonsingular size, allowing the empty block.
For the functional $\mathcal L(X^n)=c_n$ solve over $\Q$ for the
monic degree-$d$ polynomial $p$ with $\mathcal L(X^i p)=0$ for $i<d$.
If the first failure occurs at $j\ge d$, change basis through degree
$j$ to
\[
          1,\ldots,X^{d-1},\quad p,Xp,\ldots,X^{j-d}p .
\]
The blocks are orthogonal since $i+j-d<j$ for $i<d$. In the second
block $\mathcal L(X^{a+b}p^2)$ vanishes for $a+b<j-d$, and equals
$\mathcal L(X^jp)\ne0$ on the antidiagonal $a+b=j-d$. This contradicts
maximality of $d$. The resulting rational recurrence proves rationality.
On length-$d$ consecutive states the forward shift preserves the
subgroup they generate in $\Z^d$. Its characteristic polynomial on
that lattice is monic integral and annihilates the sequence. This
gives the pole assertion, with the zero sequence immediate.
\end{proof}

\begin{proof}[Proof of the Borel assertion in Theorem~\ref{thm:C}]
Write $a=\nu\{u+u^{-1}\}>0$. Lift the compact part symmetrically
to the circle and multiply by two to obtain a positive measure
$\mu$ of mass $2(1-a)$. Thus, with our Fourier convention,
\[
 c_n=\int D_n\dd\nu=a(u^n+u^{-n})+\int_{\T} z^n\dd\mu(z)\in\Z .
\]
Lemma~\ref{lem:rational} applies. The generating function minus
$a/(1-uz)$ is holomorphic in the open disk. Hence $u$ is an algebraic
integer, and every other conjugate has modulus at most one, since
the reduced denominator over $\Q$ contains all conjugate poles.
Without a unit-circle conjugate $u$ would be Pisot, excluded by
Lemma~\ref{lem:pisot}. With one, its complex conjugate is its inverse,
so the irreducible polynomial is reciprocal. No other conjugate
strictly inside the disk except $u^{-1}$ is possible. Thus $u$
is Salem and $u<1/s$. Denote its trace polynomial by $R_u$.

The signed measure $\eta=R_u(z+z^{-1})\mu$ has integral Fourier
coefficients. Indeed for $n\ge0$ its $n$th coefficient is
$\int R_u(X)D_n(X)\dd\nu(X)$, including $n=0$, and symmetry covers
negative indices. These coefficients are bounded and satisfy a rational
recurrence by Lemma~\ref{lem:rational}. Finitely many integral states
imply eventual periodicity on the nonnegative half. If the period is
$q$, express the tail as $\sum_{\omega^q=1}b_\omega\omega^n$.
For any $w\in\T$, the Ces\`aro mean of the coefficients times $w^{-n}$
tends to $\eta\{w\}$ by bounded convergence applied to the geometric
averages. Thus the $b_\omega$ are exactly the atoms and there are
no others. Their Fourier sequence is integral at every index by
periodic extension. After subtraction only finitely many Fourier
coefficients remain by reality and inversion symmetry. Uniqueness
of Fourier coefficients for finite measures follows by density of
trigonometric polynomials. The remainder is therefore a symmetric
integral Laurent polynomial times Haar probability $dm$.

Write that Laurent polynomial as $G(z+z^{-1})$ with $G\in\Z[X]$,
using the $D_n$. Away from the finitely many circle zeros of $R_u$,
division shows that $\mu$ consists of finitely many atoms and the
density $G/R_u$. This density is nonnegative. At any interior
trace root the denominator has a simple sign change, so $G$ must
vanish there. Such a root exists, and irreducibility and monic
division give $R_u\mid G$ in $\Z[X]$. The exceptional finite set
can carry only additional atoms. We conclude that the density is
a nonnegative integral symmetric Laurent polynomial of mass strictly
below two.

Its mass is its integer constant coefficient. If that mass is one,
each nonconstant Fourier coefficient has modulus strictly less than
one by the strict triangle inequality on an open arc where the
density is positive. Integrality makes the density identically one.
This would contribute half the pushforward of $dm$ under
$z\mapsto z+z^{-1}$ to $\nu$. Remove this contribution and double
what remains. The resulting finite probability has the same exterior
point and positive mass there. All its $D_n$ moments for $n>0$ are
$2c_n$, since Haar contributes zero. Its power moments are integral by
\eqref{eq:binom}. In \eqref{eq:model} all Gram entries are even,
including the diagonal. Dividing the form by two gives an integral
lattice with a primitive transverse normal of square one and the
same integral reflection. This contradicts Proposition~\ref{prop:rank}.
Thus the density has mass zero and vanishes. The finite classification
now applies to $\nu$ itself.
\end{proof}

\section{Salem's construction and the inverse map}\label{sec:pisot}

Let $\theta$ be Pisot, $P$ its monic minimal polynomial, $d=\deg P$,
$\eps=\sgn P(0)$ and $m\ge2$. If $P$ and $P^*$ have a common zero,
irreducibility and evaluation at one imply $P=P^*$, hence $P$ is
reciprocal quadratic and the two polynomials are $(z^m\pm1)P$.
Lemma~\ref{lem:pisot} suffices. Otherwise every conjugate other than
$\theta$ has modulus at least $1/\theta$ by the product of the moduli.
Equality for an individual conjugate requires a quadratic unit, and
in the nonreciprocal case that conjugate is $-1/\theta$. Thus $P$ has
no positive zero on $[0,1/\theta]$, and $\eps P^*(z)>0$ for
$z\ge\theta$.

Set
\[
             A(z)=\frac{z^m P(z)}{\eps P^*(z)} .
\]
It has modulus one on the circle and winding number $m+d-2$ by its
$m+d-1$ zeros and one pole inside. Lifting the argument starting
away from a specified circle value gives at least $m+d-2$ distinct
preimages of that value on the circle. For either sign the polynomial
is reciprocal up to sign. If there is a root $u>1$, that root and
$u^{-1}$ exhaust the remaining degree. All roots are simple, and
all crossings of the required circle value are positive, since their
signed number is the winding number. For the minus sign,
$z^mP-\eps P^*$ is negative at $\theta$ and positive for large
positive $z$. Its sole root above one exceeds $\theta>1/s$.

\subsection{The measure for the plus sign}
Write $S=z^mP+\eps P^*$ and assume $S(u)=0$, $u>1$. Then
$u<\theta$. Define
\begin{equation}\label{eq:J}
 J=\frac{1-A}{1+A}=1-\frac{2z^mP}{S}
                  =\sum_{S(b)=0}\omega_b\frac{b+z}{b-z},
 \qquad \omega_b=-\frac1{bA'(b)}.
\end{equation}
The coefficient follows by comparing residues. The inversion identity
$J(1/z)=-J(z)$ gives $\omega_b=\omega_{1/b}$, and the pole-free
difference is constant, hence zero by the same identity. On the
circle $-bA'(b)$ is the positive argument derivative at $A(b)=-1$.
At $t=u^{-1}$ the numerator $\eps P^*(t)-t^mP(t)=2\eps t^dP(u)$
has sign $-\eps$, since $P(u)<0$. On the left of $t$ the denominator
$S$ has sign $\eps$ from its value at zero and absence of another root
there. Hence $\omega_t=\omega_u<0$.

Let $r_n=\sum_b\omega_b b^{-n}$. Then $r_{-n}=r_n$, $r_0=1$,
and \eqref{eq:J} gives $J=1+2\sum_{n\ge1}r_nz^n$. Since $S(0)=\eps$
and $m\ge2$, $r_n\in\Z$ and $r_1=0$. Place mass
\[
                    (2-b-b^{-1})\omega_b/2
\]
at $b+b^{-1}$ for each pole, adding coincident masses. All are
nonnegative and the exterior mass is positive. The total is
$r_0-r_1=1$. The $D_n$ moments are
\begin{equation}\label{eq:diff}
                C_n=2r_n-r_{n-1}-r_{n+1}.
\end{equation}
Thus the power moments are integral by \eqref{eq:binom}.
Theorem~\ref{thm:C} proves the gap. At exponent one the vanishing
of $r_1$ is lost.

\subsection{Recovering all inputs}
For $u=\LL$ take the row $(I,h)$ of the resulting measure. For
$H=1+\sum_{n\ge1}C_nz^n$ summing \eqref{eq:diff} gives
\[
 J=\frac{1+z}{1-z}-\frac{2zH}{(1-z)^2}.
\]
Substituting \eqref{eq:cauchy} and solving for $A$ yields
\begin{equation}\label{eq:inverse}
           A=z\,\frac{(1+z)\hatp h-\hatp Q}
                     {\hatp Q-z(1+z)\hatp h}.
\end{equation}
Cancel the polynomial gcd, take $m$ to be the order at zero of the
numerator, divide it by $z^m$ and normalize the result to be monic.
This is $P$ since $P(0)\ne0$ and $P,P^*$ are coprime. In particular
there is at most one input per row.

We verify the converse, including the location of every root of the
recovered $P$. For each row let $D=L\prod_{j\in I}\Phi_j$.
Exact polynomial arithmetic gives $1\notin I$ and
\begin{equation}\label{eq:pisottest}
\begin{aligned}
 A&=-z^mP/P^*,\qquad P\in\Z[z]\ \text{monic},\quad P(0)<0,\quad P(1)<0,\\
 \gcd(P,P^*)&=1,\qquad z^mP-P^*=(z-1)D,\qquad
                    1-2h(2)/Q(2)>0 .
\end{aligned}
\end{equation}
The gcd rules out unit-circle roots of $P$, since $P$ is real.
Every circle preimage of $-1$ is simple by the polynomial identity.
We show that its orientation is positive. At a circle root $b\ne1$
of $D$, the kernel in \eqref{eq:cauchy} is the average of
$(b+z)/(b-z)$ and its inverse-frequency partner, with the two
identical at $-1$. The weight in $H$ is positive and
$-2b/(1-b)^2=2/|1-b|^2>0$. Thus the corresponding coefficient
in $J$ is positive. At one it is $1-2h(2)/Q(2)>0$, by substituting
$H=(1-z^2)\hatp h/\hatp Q$. Since these coefficients equal
$-1/(bA'(b))$, all crossings have positive orientation.

By \eqref{eq:pisottest} their number is $m+\deg P-2$, because $D$
has just one off-circle pair. If $k$ roots of $P$ are outside the
circle with multiplicity, the winding number is $m+\deg P-2k$.
Thus $k=1$. The sign at one and monicity supply a positive real root
above one. Any remaining monic integral factor would have all roots
strictly inside the circle and nonzero integer constant term, which
is impossible. Hence $P$ really is the minimal polynomial of a Pisot
number. This proves sufficiency and completes Theorem~\ref{thm:D}.

For example the three rows with $m>2$ give
\[
\begin{array}{c|l}
 m&P(z)\\ \hline
 3&z^8-z^6-2z^5-2z^4-2z^3-2z^2-2z-1\\
 4&z^7-z^5-z^4-z^3-z^2-z-1\\
 8&z^3-z-1 .
\end{array}
\]
These are precisely the three inputs of \cite[Theorem 1]{Exp}.
For $m=2$, among the 32 entries in the inside list of the
\href{https://zenodo.org/records/25095028/files/salem-exponent-three-code-and-logs.zip}
{archived exponent-two data} of Timothy Alec Salem's
\emph{salem-exponent-three} project, exactly 19 have Salem factor $L$.
Comparison of the full coefficient tuples gives the same 19 as
\eqref{eq:inverse}. This comparison records provenance and is not
used in the proof.

\section{Boundary cases and open questions}\label{sec:limits}

\subsection{Negative index}
Let $(\Gamma,U,a)$ be the period-twelve example in
Section~\ref{sec:twelve}. On $n\ge2$ orthogonal copies use
\[
        (x_1,\ldots,x_n)\longmapsto(Ux_n,x_1,\ldots,x_{n-1}).
\]
Its $n$th power is diagonal $U$, so the radius is $\LL^{1/n}$,
strictly below $\LL$ and tending to one. If $v_\pm$ are null
eigenvectors of $U$ with eigenvalues $\LL^{\pm1}$, the new real
eigenvectors have coordinates $\LL^{\mp j/n}v_\pm$ for $0\le j<n$.
Their mutual pairing is $n(v_+,v_-)$. The integral reflecting normal
$(a,0,\ldots,0)$ has split projection square $1/n$ times the original
positive square, as follows by pairing with these two vectors.
Thus there is a transverse meeting on that invariant plane. This is
a counterexample for the radius at higher index. There are additional
expanding eigenvalues, so it gives no small Mahler measure.

\subsection{Rational reflections and containing mirrors}
For any Salem number $\lambda$ take $\Z[\lambda]$, multiplication
by $\lambda$, and
\[
              (x,y)=\operatorname{Tr}_{\Q(\lambda)/\Q}(x\bar y),
              \qquad \bar\lambda=\lambda^{-1}.
\]
The involution exists by reciprocity and preserves the order since
$\lambda$ is a unit. This integral symmetric form has one split
plane from the real places and positive planes from the complex
pairs. The primitive vector $1$ has positive split projection square
and rational reflection. To force nonintegrality, add an orthogonal
fixed vector $e$ of square two and use $1+Ne$ for sufficiently large
integer $N$. Its split projection is unchanged and the coefficient
subtracted along this primitive vector in reflecting $1$ is
$2(1,1)/((1,1)+2N^2)$, strictly between zero and one.

Conversely a lattice radius below $20/17$ must be Salem by
Section~\ref{sec:class}. Thus the lower bound with merely rational
reflections, even requiring a nonintegral one, is equivalent to the
unrestricted \emph{smallest Salem number} assertion. Allowing a
containing mirror gives the same reduction by using $e$ alone.
For a concrete failure of integrality, adjoin such an $e$ to the
period-twelve example. The normal $a+2e$ has square ten, its
reflection subtracts $2/5$ times that normal from $a$, and the
normalized first orbit pairing is $8/5$ since $(a,Ua)=0$.
If the normalized orbit pairings alone are integral, the cyclic
lattice still supplies an integral reflection and the bound follows.

\subsection{Preservation of the lattice}
On the plane with form $\diag(1,-1)$ the rational boost
\[
                   \frac1{399}\begin{pmatrix}401&40\\40&401\end{pmatrix}
\]
has radius $441/399<\LL$. Its axis meets the integral spacelike
coordinate mirror transversely. It does not preserve $\Z^2$. Replacing
the diagonal and off-diagonal entries by $(1+t^2)/(1-t^2)$ and
$2t/(1-t^2)$ for positive rational $t$ tending to zero gives radii
tending to one.

\subsection{The size hypothesis in the lag argument}
For comparison, sequences of orbit vectors with nonpositive
off-diagonal pairings can have arbitrary delay without a residual
radius bound. Take an orthogonal basis $a_0,\ldots,a_{d-1},u$
of squares $2,\ldots,2,-16$, $d\ge3$. Shift $a_i$ to $a_{i+1}$
for $i<d-1$ and send
\[
              a_{d-1}\longmapsto-3a_0+u,\qquad
              u\longmapsto-8a_0+3u .
\]
The two new columns have the required norms, zero pairing and
determinant $-1$ in the target plane, giving an integral
sheet-preserving isometry. The first weight has size six at $d$.
For the iterate at $d+n$ write $-\sum A_i a_i+cu$, starting with
$A_0=3$, other $A_i=0$ and $c=1$. The update is
\[
       A'_0=8c-3A_{d-1},\qquad A'_i=A_{i-1}\ (i>0),\qquad
       c'=3c-A_{d-1}.
\]
Inductively $0\le A_{d-1}\le c$, $c'\ge2c$, $0<A'_0\le3c'$.
Indeed the last coordinate is initially zero and thereafter a value
of $A_0$ delayed by $d-1$ steps, bounded by $3c/2^{d-1}\le c$
using the previous growth inequalities. Thus every later pairing
has the prescribed sign, and the radius is at least two. This
example concerns the sign condition alone.

\subsection{Open problems}
Does every Salem polynomial admit a monic strict integral trace
interlacer after some finite cyclotomic supplement? A positive
answer would give the sharp Salem lower bound by
Theorem~\ref{thm:C}. Neither that existence problem nor unrestricted
Lehmer's problem is resolved here. In particular, for general monic
integral polynomials of Mahler measure greater than one, a uniform
gap from one remains outside the present argument.

\appendix
\section{Exact finite certificates}\label{app:check}

The accompanying \texttt{verify\_certificates.py} uses integer and
rational arithmetic. The functions \texttt{windows}, \texttt{moments},
\texttt{one\_orbit}, \texttt{pairs}, \texttt{multiple},
\texttt{multi\_check}, \texttt{unrestricted} and \texttt{check\_cases}
perform the searches and reconstructions in that order. Here are the
invariants needed to reproduce the finite parts.

\subsection{Outward enclosures in the two-block test}
Write $D=340\cdot2^{24}$, $t=DY$ and $V=2^{16}$. A node consists of
a word centered at $x$ and integer endpoints $l,r$ enclosing every
feasible \emph{real} $t$, initially $[2D,689\cdot2^{24}]$. Endpoints
are never a sampling grid. For radius one, left and right extensions
$j,i$ satisfy the two linear inequalities
\[
              |D(j+i)-tw_x|\le2t+2Dw_1 .
\]
At larger radii put both corner indices first. Form
$D(A+\delta H)$, $\delta=\pm1$, with new weights set to zero.
The entries are affine integral polynomials in $t$. Restoring the
weights adds $\delta D\diag(j,i,0,\ldots,0)$. Choose two integral
test vectors beginning with $(V,0)$ and $(0,V)$. Compression to
their span gives
\[
 \begin{pmatrix}
  a+At+\delta DV^2j & b+Bt\\
  b+Bt & c+Ct+\delta DV^2i
 \end{pmatrix}
\]
where the capitals here denote local scalar slopes. All coefficients
are evaluated on the original matrices.

The routine \texttt{trial} uses rounded elimination in reverse
interior order at an endpoint, adding 128 to each trial pivot, to
choose the remaining coordinates. If an adjusted pivot is nonpositive,
it returns instead a vector with both first entries zero. Its exact
quadratic form gives a linear necessary inequality independent of
$i,j$. Retry only after strict shrinkage of the integer enclosure.
Otherwise use the two scaled coordinate vectors. Thus no decision
depends on an approximate pivot sign, and retries terminate.

For fixed admissible $j$, intersect with both first-diagonal tests.
From the last diagonal for $\delta=-1$ one obtains
$i\le\lfloor\max(c+Cl,c+Cr)/(DV^2)\rfloor$. For $\delta=1$ negate
the corresponding floor to obtain a lower bound. At radius one use
the scalar tests with $j$ already inserted. Enumerate every nonnegative
integer between the bounds and impose the diagonal and determinant
inequalities for both signs. A linear lower bound is rounded down
and an upper bound up.

For a quadratic $at^2+bt+c\ge0$ use the following outward rule.
If both ends pass, retain the interval. If just one passes, bisect
from the failing end to a passing point, retaining the adjacent
failing integer as outer bound. With opposite endpoint tests the
feasible portion is on the passing side, possibly just its endpoint.
If both ends fail, convexity excludes $a>0$. For $a<0$ require an
interior maximum and nonnegative discriminant. Test the integers
bracketing the vertex. If neither passes, retain the whole unit
interval between them. Otherwise use a passing integer as anchor
for the two bisections. This covers a double root and arbitrarily
short feasible intervals. The affine case is handled first.
Induction on extensions proves that an actual word has a retained
node at every required radius. Terminal nonemptiness triggers an
assertion failure. In particular no inference uses an untested
maximum location of $x$.

\subsection{Bordering and stopping}
At each active node store for each weight its last positive block
$G$ by $\Delta=\det G$ and $B_G=\operatorname{adj}G$. The empty
determinant is one. The initial block for the constant weight $f_0$ is $(1)$.
For a border $v,t$ write
\[
 G'=\begin{pmatrix}G&v\\v^t&t\end{pmatrix},\quad
 p=\binom{-B_Gv}{\Delta},\qquad
 \Delta'=\Delta t-v^tB_Gv.
\]
Then $G'p=(0,\ldots,0,\Delta')^t$. At $\Delta'>0$ the new
adjugate has last column $p$, last row $p^t$, and leading block
\[
                (\Delta'B_G+(B_Gv)(B_Gv)^t)/\Delta .
\]
These formulas follow by multiplication, and exact division is checked.
At zero the coefficient vector $p$ divided by its content gives the
polynomial used in Section~\ref{sec:one}. Orthogonality is rechecked
on the stored moments. No zero block is inverted. When both tests
vanish the first one suffices. In the first tree write the two
determinants as $b_i+t_i j$ using \eqref{eq:return}. A possible
return tests $b_i-2t_i\ge0$ for each $i$ before imposing
\eqref{eq:budget}. Its polynomial divisibility is checked directly.
Depth 89 is a checked outcome with a failing assertion on any deeper
entry. In the second tree the variable is $M_n$ itself and the depth
36 exclusion follows from \eqref{eq:freq}.

\subsection{Gram matrices, phases and polynomial tests}
For a symmetric matrix, a negative pivot rejects positive
semidefiniteness. A zero pivot requires a zero remaining row by
the two by two minors. Such a row and column may be removed, except
that strict positivity rejects zero. At a positive pivot take a
Schur complement. The code allows positive row scalings of a
symmetric matrix. Eliminating the scaled pivot gives the same
positive row scalings of the true Schur complement, and reducing
a row by its content preserves this invariant. Determinants instead
use exact fraction-free elimination with cofactor expansion when
a leading pivot vanishes.

For diagram identification, partition vertices by distance from a
chosen start and by the diagonal and multiset of incident directed
entries with neighboring diagonals. Try all tied orders and all
starts of minimum local label. The key is the least resulting full
matrix, so equal keys imply an actual permutation. The interpolation
in \eqref{eq:phase} is unique after multiplication by one copy of
each variable, since the degree in each is at most two.
For \eqref{eq:folded} multiply row $i$ by $1-z^{d_i}$, clearing
all denominators since $e_{ij}\mid d_i$. The degree is at most
$\sum d_i$, also clear from the formal action. Evaluation at
$-2,-3,\ldots,-2-\sum d_i$ therefore determines the polynomial.
Checks of all trace factorizations use
$z^j-1=\prod_{l\mid j}\Phi_l$ and $\Phi_j=\hatp{\Psi_j}$ for
$j>2$, with the endpoints treated separately.

\subsection{Independent checks}
The second program \texttt{verify\_independent.py} checks the common
part through the minimal families. It uses $340\cdot2^{28}(Y-2)$,
integer square-root enclosures, a different pivot order, orthogonal
polynomials for the first moment tree, permutation expansion for
phases and direct word products with Newton identities. It visits
158233 and 169958 block nodes, respectively, again with empty
terminal layers. These counts depend on the enclosure choices.
It agrees on the 47066 first-tree nodes, the singular and return
cases and the five minimal families. The attachment costs, second
tree and Pisot inversion are checked by the first program. Neither
implementation is a proof-assistant formalization.

\section*{Disclosure}
The author used generative AI tools in developing the arguments,
writing and testing the verification programs, and drafting the
manuscript. The author takes responsibility for the mathematical
claims and the final text.

\end{document}